\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\newcommand{\dd}{\mathrm d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\allowdisplaybreaks
\title{Coupling-uniform exclusion of vacuum entanglement harvesting near zero detector gap: pairs and arbitrary finite arrays}
\author{Lin Tao\\ Independent Researcher, Shanghai, China\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{25 December 2026\quad Public research draft (Rev. 3)}
\begin{document}
\maketitle
\begin{abstract}
For two spatially smeared Unruh--DeWitt qubits coupled to the free scalar vacuum with strictly spacelike interaction supports, we prove an open nonzero low-gap region of exact output separability, uniformly over both coupling strengths, including arbitrarily weak and arbitrarily strong coupling. The sufficient criterion requires bounded integrated one-particle smear norms and a uniformly positive two-field covariance at zero gap. A diagonal congruence compensates for the vanishing partial-transpose eigenvalues on the zero-coupling axes. Gaussian conditional averaging at zero gap supplies a uniform strict scaled positivity margin. Small-coupling Fock estimates and a bounded spin-gap perturbation estimate at large coupling preserve this margin at nonzero gaps. The criterion applies uniformly to a fixed smooth spatial-profile family approaching null contact, and to a shrinking scale-invariant massless family with fixed dimensionless smearing. We also identify the cubic Wick sector of the sixth-order coherence and show explicitly how a nonzero three-bridge coefficient is compatible with exact absence of entanglement. For any finite array we prove a fully separable nonzero-gap window uniformly in all couplings, rather than inferring multipartite separability from partial transposes. A local conjugate-smear commutator bound supplies a covariance floor independent of array size and arrangement for physical translated probes. The sufficient gap window depends explicitly on size: an exponential sufficient bound holds for massive arrays and massless line arrays with summable instantaneous correlations. We also prove an array-size-independent individual gap cutoff for exact full separability at sufficiently weak coupling for each finite array. The entire coupling-filtered leading Gram matrix equals a strictly interior complex Gaussian product mixture, with a necessary local commutator correction to the variance. These results do not cover the pointlike limit, arbitrarily large gaps, or fixed nonzero gap and coupling as the array size diverges.
\end{abstract}

\section{Introduction}
Entanglement harvesting is a way of testing field correlations by local interactions with initially independent probes. The inability of degenerate Unruh--DeWitt (UDW) detectors to extract spacelike vacuum entanglement is established in perturbative work by Pozas-Kerstjens, Louko and Mart\'in-Mart\'inez \cite{zero} and in the nonperturbative simple-generated-interaction framework of Simidzija, Jonsson and Mart\'in-Mart\'inez \cite{general}. We do not claim a new result at precisely zero gap.

An open neighborhood of zero gap that is \emph{uniform in both coupling strengths} is a different question. Positivity of the partial transpose at a fixed nonzero coupling and zero gap can imply stability by continuity. It does not directly control the coupling axes, on which the two-detector state is rank deficient, nor does compactness in bounded coupling sets control arbitrarily strong interactions. These issues matter when assessing whether higher perturbative terms or an approaching light cone might defeat the zero-gap barrier.

We prove a uniform small-gap no-harvesting theorem under explicit regularized field assumptions. We first construct a quantitative zero-gap positivity margin after a coupling-dependent congruence, then propagate it to a genuinely nonzero-gap region in the exact unitary model. The theorem is applied to a real family of translated smooth probes that approach null contact. We also connect the result to the three-cross-contraction part of the sixth-order detector coherence. The sign of an isolated Wick sector is not the sign of the smallest eigenvalue of the actual partial transpose.

\section{Model and exact evolution}
Let the source be the free real scalar field of mass $m\geq0$ in the $3+1$-dimensional Minkowski vacuum $|0\rangle$. Both detectors are qubits initialized in $|g_Ag_B\rangle$. Their real coupling strengths are $\lambda_A,\lambda_B$, their gaps are $\Omega_A,\Omega_B\geq0$, and the interaction-picture Hamiltonian over the interval $I_T=(-T/2,T/2)$ is
\begin{align}
 H(t)&=\sum_{\nu=A,B}\lambda_\nu\mu_{\Omega_\nu}(t)\Phi_\nu(t),\\
 \mu_\Omega(t)&=e^{i\Omega t}\sigma^++e^{-i\Omega t}\sigma^- ,\\
 \Phi_\nu(t)&=\int\Lambda_\nu(t,x)\phi(t,x)\dd^3x .
 \label{ham}
\end{align}
The real smooth compact spacetime tests $\Lambda_\nu$ are retained with nonzero spatial width. They may be products of a smooth compact time switching and a smooth spatial test. Their supports are strictly spacelike from each other, so all cross-station field commutators vanish. No signaling, postselection, or adjustment of detector counterterms is allowed. All field smears in a given family use the same physical normalizations.

Write $\Phi_\nu(t)=a(f_{\nu,t})+a^\dagger(f_{\nu,t})$ in the standard free Fock representation. Smooth compact spatial profiles in the stated dimension ensure square integration of $f_{\nu,t}$ including for $m=0$; the time dependence is norm-continuous. Define the uniform integrated one-particle norm bound
\begin{equation}
 M=\max_{\nu=A,B}\int_{I_T}\|f_{\nu,t}\|\dd t <\infty .
 \label{M}
\end{equation}
We shall use a common upper bound $M$ when considering families. The real integrated fields $Y_\nu=\int_{I_T}\Phi_\nu(t)\dd t$ commute strongly between stations. Their joint vacuum spectral distribution is a centered real Gaussian with covariance
\begin{equation}
 \Sigma_{\mu\nu}=\langle0|Y_\mu Y_\nu|0\rangle,\qquad
 s_{\min} I\preceq\Sigma\preceq s_{\max}I,
 \quad0<s_{\min}\leq s_{\max}<\infty .
 \label{cov}
\end{equation}
The positive lower bound is an explicit assumption, verified in Section \ref{sec:contact} for a near-contact family, rather than guessed from abstract correlations.

At zero gap the exact single-station propagator is a conditional Weyl operator, multiplied by a scalar phase:
\begin{equation}
 U_{\nu,0}=e^{i\theta_\nu}\exp(-i\lambda_\nu\sigma_xY_\nu).
 \label{Weyl}
\end{equation}
This is the finite-time Weyl solution of the linear field coupling, since at distinct times the field commutator is scalar and $\sigma_x^2=I$. The smoothed field also gives this propagator on every subinterval. For nonzero gap, use the propagator $V_{\nu,\Omega}(t_f,t_i)$ in the detector frame with generator
\[
 \lambda_\nu\sigma_x\Phi_\nu(t)+\tfrac12\Omega_\nu\sigma_z.
\]
The added spin energy is bounded. Thus the nonzero-gap propagator is defined by a bounded perturbation relative to the exact Weyl propagator, and return to the interaction picture gives
\[
 U_{\nu,\Omega}=e^{i\Omega_\nu t_f\sigma_z/2}
               V_{\nu,\Omega}(t_f,t_i)e^{-i\Omega_\nu t_i\sigma_z/2},
 \quad (t_i,t_f)=(-T/2,T/2).
\]
This construction avoids assuming operator-norm convergence of an unbounded-field Dyson expansion. The single-station propagators are local in their own detector and field regions: the gapless propagators are Weyl operators of local smears (limits of Riemann approximants in the one-particle norm), and the bounded-perturbation construction stays in the same local algebra. Locality implies $U=U_AU_B=U_BU_A$.

Define the actual field Kraus amplitudes $K_\nu^i=\langle i|U_\nu|g\rangle$, $i\in\{g,e\}$, which are contractions. The exact two-detector state $\rho_\Omega$ is the Gram matrix of
\begin{equation}
 v_{ij}=K_A^i K_B^j|0\rangle,\qquad
 (\rho_\Omega)_{ij,kl}=\langle v_{kl},v_{ij}\rangle.
 \label{gram}
\end{equation}
In particular $\rho_\Omega$ is a physical positive density matrix without perturbative truncation. Write $\Gamma$ for partial transposition of detector B in the chosen $g,e$ basis.

\section{A uniform no-harvesting criterion}
\begin{theorem}[Open low-gap region]\label{thm:main}
Under (\ref{ham})--(\ref{cov}), there is a positive number $\varepsilon_*$ depending only on $M,s_{\min},s_{\max}$ such that if
\begin{equation}
           T(\Omega_A+\Omega_B)\leq\varepsilon_* ,
 \label{window}
\end{equation}
the exact state $\rho_\Omega$ is separable for \emph{every} real pair
$\lambda_A,\lambda_B$. The same $\varepsilon_*$ applies to any strictly spacelike family satisfying the same bounds $M,s_{\min},s_{\max}$. The result is valid for positive gaps in a nonempty open interval; it does not require an upper bound or lower nonzero bound on either coupling.
\end{theorem}
The proof derives an explicit conservative $\varepsilon_*$; it is a sufficient window, not an optimal threshold.

\subsection{A scaled zero-gap positivity margin}
For nonzero couplings set
\begin{equation}
 r_\nu=\min(|\lambda_\nu|,1),\quad
 D_\nu=\diag(1,r_\nu),\quad D=D_A\otimes D_B .
 \label{D}
\end{equation}
This is an algebraic congruence, not a physical filter or postselection.
\begin{lemma}\label{lem:zero}
There is $c_*>0$ depending only on the covariance bounds such that
\[
      D^{-1}\rho_0^\Gamma D^{-1}\succeq c_* I
\]
for every pair of nonzero couplings.
\end{lemma}
\begin{proof}
By (\ref{Weyl}), and the joint spectral theorem for $Y_A,Y_B$, the two-probe zero-gap state is the classical Gaussian average
\[
 \rho_0=\mathbb E\bigl[R_A^{\rm pure}(Z_A)\otimes
                         R_B^{\rm pure}(Z_B)\bigr],
 \quad Z\sim\mathcal N(0,\Sigma),
\]
where $R_\nu^{\rm pure}(z)=|\psi_\nu(z)\rangle\langle\psi_\nu(z)|$ and
\[
 |\psi_\nu(z)\rangle=\cos(\lambda_\nu z)|g\rangle
                           -i\sin(\lambda_\nu z)|e\rangle .
\]
The local time-ordering phases cancel. This already yields the familiar zero-gap separability; to get a \emph{uniform scaled} positive lower bound we use the full-rank covariance (\ref{cov}).

Put $s=s_{\min}/2>0$. Decompose the real Gaussian $Z=Z'+Y$, where the residual covariance of $Z'$ is $\Sigma-sI$, and the two components of $Y$ are independent $\mathcal N(0,s)$, independent of $Z'$. Conditional on $Z'=z$, the two averaged local states factorize. Write $R_\nu(z_\nu)=\mathbb E_{Y_\nu}R_\nu^{\rm pure}(z_\nu+Y_\nu)$. The Bloch-vector magnitude of $R_\nu$ is $e^{-2s\lambda_\nu^2}$, since the only varying phase in the rotation average is $e^{2i\lambda_\nu Y_\nu}$. Hence
\[
 \det R_\nu(z_\nu)=\frac{1-e^{-4s\lambda_\nu^2}}4.
\]
Set $M_\nu(z)=D_\nu^{-1}R_\nu(z)D_\nu^{-1}$. If $0<|\lambda_\nu|\leq1$, concavity of $1-e^{-4s x}$ for $0\leq x\leq1$ yields
\[
 \det M_\nu(z)=\frac{1-e^{-4s\lambda_\nu^2}}{4\lambda_\nu^2}
                   \geq d_s:=\frac{1-e^{-4s}}4>0.
\]
For $|\lambda_\nu|\geq1$ its determinant has the same lower bound by monotonicity. If $|\lambda_\nu|\leq1$, then
\[
 \tr M_\nu(z)\leq 1+
 \frac{\mathbb E\sin^2(\lambda_\nu(z+Y_\nu))}{\lambda_\nu^2}
 \leq 1+z^2+s.
\]
For $|\lambda_\nu|\geq1$ the trace is one. For a positive two-by-two matrix its least eigenvalue is at least determinant divided by trace. Therefore
\[
     M_\nu(z)\succeq \frac{d_s}{1+z^2+s} I .
\]
Transposition preserves this bound, and the real diagonal scaling commutes with the local transpose.

Since $\mathbb E|Z'|^2\leq2s_{\max}$, the event $|Z'|^2\leq4s_{\max}$ has probability at least $1/2$. On this event the local bound gives at both stations $M_\nu\succeq d_s/(1+4s_{\max}+s)I$. Conditional independence yields
\[
 D^{-1}\rho_0^\Gamma D^{-1}
       =\mathbb E\bigl[M_A(Z'_A)\otimes M_B(Z'_B)^{\mathsf T}\bigr].
\]
Each integrand is positive; integrating the lower bound only over the event gives the claim with
\begin{equation}
     c_*=\frac12\left(\frac{d_s}{1+4s_{\max}+s}\right)^2 .
 \label{cstar}
\end{equation}
\end{proof}
The actual unscaled least PPT eigenvalue can tend to zero on the coupling axes. The congruence removes precisely the local excitation-amplitude scales, and its margin is uniform even as either strength tends to infinity.

\subsection{A coupling-uniform gap perturbation}
For $i\in\{g,e\}$ put $p(i)=0,1$ respectively and
\[
 \widetilde v_{ij,\Omega}
             =v_{ij,\Omega}/(r_A^{p(i)} r_B^{p(j)}).
\]
\begin{lemma}\label{lem:gap}
There are finite positive constants $C_0,C_1$ depending only on $M$ such that
\begin{align}
 \|\widetilde v_{ij,\Omega}\|&\leq C_0,\\
 \|\widetilde v_{ij,\Omega}-\widetilde v_{ij,0}\|
        &\leq C_1 T(\Omega_A+\Omega_B)
 \label{gapbound}
\end{align}
for all nonzero real couplings and all nonnegative gaps.
\end{lemma}
\begin{proof}
The key is to use different estimates for small and large coupling at each station.

\paragraph{Large coupling: bounded spin energy.}
Duhamel's formula for the bounded perturbation in the detector frame gives
$\|V_{\nu,\Omega}-V_{\nu,0}\|\leq \Omega_\nu T/2$ irrespective of $\lambda_\nu$. The two endpoint spin rotations contribute at most another $\Omega_\nu T/2$ in operator norm. Thus
\begin{equation}
 \|U_{\nu,\Omega}-U_{\nu,0}\|\leq\Omega_\nu T ,
 \label{Duhamel}
\end{equation}
and the same bound applies to differences of the Kraus amplitudes. All individual amplitudes are contractions. We use this bound for $|\lambda_\nu|\geq1$ so $r_\nu=1$. This step does not estimate particle number after a strongly coupled evolution.

\paragraph{Small coupling: extract the excitation factor.}
For a linear bosonic smear $\Phi(f)$ on states with particle support at most $k$, the norm estimate is $\|\Phi(f)\psi\|\leq2\sqrt{k+1}\|f\|\|\psi\|$, and it raises the particle support by at most one. Inductively an ordered $n$-field word on vacuum has norm at most
\[
         2^n\sqrt{n!}\prod_{j=1}^n\|f_{t_j}\|.
\]
The spin monopole factors each have norm one. Integrating over the ordered time simplex shows that the order-$n$ Dyson coefficient acting on vacuum has norm at most $(2M)^n/\sqrt{n!}$. The difference of the same coefficient at gap $\Omega$ and gap zero is bounded by an additional factor $n\Omega T/2$ by telescoping the product and using
\[
 \|\mu_\Omega(t)-\sigma_x\|\leq\Omega |t|.
\]
Each monopole flips the spin; only odd $n\geq1$ contribute to $K^e$, and only even $n$ to $K^g$. For $|\lambda|\leq1$ the sums converge absolutely after extracting $|\lambda|^{p(i)}$. The estimates also hold with any fixed additional power of $n+1$ in the summand. In particular the extra $\sqrt{n+1}$ factor needed for one additional field operator is summable. The sums on the vacuum, or on a fixed finite-particle vector with the corresponding polynomial modification of the bound, give the actual solution of the time-dependent evolution equation: the series and its termwise field action converge on bounded time intervals, and norm-continuity of the smeared one-particle vectors permits differentiation of the time integrals. The resulting strong solution with the given initial vector agrees by uniqueness with the unitary constructed from the Weyl propagator and the bounded spin perturbation. Thus these are norm estimates for the state, not estimates for an unverified truncated series.

\paragraph{Two small couplings.}
With $|\lambda_A|,|\lambda_B|\leq1$, bound the two ordered words jointly on vacuum. Their orders $a,b$ have total particle-word length $a+b$, and separately ordered time integrals. Since
\[
 \frac{\sqrt{(a+b)!}}{a!b!}
 \leq\frac{2^{(a+b)/2}}{\sqrt{a!b!}},
\]
the joint coefficient norm is at most
\[
 \frac{(2\sqrt2 M)^a}{\sqrt{a!}}
 \frac{(2\sqrt2 M)^b}{\sqrt{b!}} .
\]
The gap difference is bounded by the same expression times $(a\Omega_A+b\Omega_B)T/2$. The combined Dyson evolution rearranges into the two station orders by the vanishing cross commutators; absolute convergence on vacuum follows from this bound. It equals the exact product established in Section 2. Spin parity extracts $r_A^{p(i)}r_B^{p(j)}$ in the two sums. Hence one may bound the results by products of the finite sums
\[
 S=\sum_{n\geq0}\frac{(2\sqrt2 M)^n}{\sqrt{n!}},
 \qquad
 S_1=\sum_{n\geq0}\frac{n(2\sqrt2 M)^n}{\sqrt{n!}}.
\]

\paragraph{Mixed or two large couplings.}
If one station is small and the other large, put the large-station Kraus amplitude on the left of the small-station amplitude using their commutativity. The norm of the product acting on vacuum is at most the norm of the small-station vector; a difference is bounded by the sum of its small-station gap difference and that vector norm times (\ref{Duhamel}) for the large station. No assumption on particle excitation at large coupling is required. If both stations are large use the product of contractions and (\ref{Duhamel}) for each. All cases of (\ref{gapbound}) are therefore covered, for example by
\begin{equation}
 C_0=S^2,\qquad C_1=S^2+SS_1.
 \label{Cconst}\qedhere
\end{equation}
\end{proof}
The argument distinguishes the bounded gap perturbation at strong coupling from the excitation scales at weak coupling, where the field generator is unbounded.

\subsection{Exact separability}
\begin{proof}[Proof of Theorem \ref{thm:main}]
For nonzero couplings, use the positive diagonal congruence $D$ in (\ref{D}). The $(ij,kl)$ entry of the scaled partial transpose $D^{-1}\rho_\Omega^\Gamma D^{-1}$ is the Gram pairing of scaled vectors $\widetilde v_{i l,\Omega}$ and $\widetilde v_{k j,\Omega}$, with the same inner product convention as (\ref{gram}). Indeed interchanging the B indices does not change the sum of the B excitation exponents in the denominator; the same is true for the A indices. By Lemma \ref{lem:gap}, each scaled entry differs from its zero-gap value by at most
$2C_0C_1T(\Omega_A+\Omega_B)$, using Cauchy--Schwarz and telescoping the two factors. A four-by-four matrix has operator norm at most four times the maximum entry magnitude. Consequently
\[
 \bigl\|D^{-1}(\rho_\Omega^\Gamma-\rho_0^\Gamma)D^{-1}\bigr\|
       \leq8 C_0C_1T(\Omega_A+\Omega_B).
\]
By Lemma \ref{lem:zero}, choosing
\begin{equation}
       \varepsilon_* = \frac{c_*}{16 C_0C_1}>0
 \label{epsstar}
\end{equation}
ensures $D^{-1}\rho_\Omega^\Gamma D^{-1}\succeq(c_*/2)I$.
Congruence by invertible $D$ preserves positivity. The Peres--Horodecki criterion for two qubits \cite{P,H} gives separability of $\rho_\Omega$. On either coupling axis there is no interaction at that station and the corresponding detector stays in its initial ground state; separability is immediate. This includes all real coupling strengths and all gaps in (\ref{window}), with the same constant depending only on the uniform bounds.
\end{proof}

\section{Application to a near-contact family}\label{sec:contact}
We now show that the covariance assumption is not merely an abstract restriction on impossible independently prescribed correlators. Choose fixed real smooth time switching $\chi$ supported in $[-T/2,T/2]$, a nonnegative radial smooth spatial test $F$ supported in the ball $B_R$ with $R>0$, and use their identical translated products at the two stations, separated along the first spatial axis by $d$. Take
\[
               d\in(2R+T,2R+T+D_0]
\]
for a fixed $D_0>0$. The spacelike support condition is strict. If the support reaches the switching endpoints and the ball boundary in closure, the minimum spacelike interval approaches zero as $d\downarrow2R+T$. The smears are smooth with no requirement of a nonzero boundary value.

The wavefunction for a gapless integrated field, up to a conventional constant, is
\[
       f(k)=\widehat\chi(\omega_k)\widehat F(k)/\sqrt{2\omega_k},
       \qquad \omega_k=\sqrt{|k|^2+m^2}.
\]
Use the usual momentum measure and fix nonzero profiles with nonvanishing on-shell wavefunction (for normalized smooth compact radial spatial and nonzero time profiles this follows, for instance, from analyticity and nontrivial Fourier transforms). The variance $v=\|f\|^2>0$ is independent of $d$. The real cross covariance is
\[
       c(d)=\operatorname{Re}\int |f(k)|^2 e^{ik_1d}\dd\mu(k),
 \quad \dd\mu(k)=\dd^3k/(2\pi)^3 .
\]
Dominated convergence yields continuity in $d$, including at the endpoint of the closed interval. For any $d>0$, $|c(d)|<v$: equality would force the translation phase to be a fixed sign on almost every point of the positive weight, impossible on its open nonzero set. (Even equality in modulus of the complex inner product would require a constant phase.) By compactness on the closure of the positive-distance interval,
\[
 s_{\min}=v-\max_{d\in[2R+T,2R+T+D_0]}|c(d)|>0,
 \qquad s_{\max}=2v.
\]
The instantaneous one-particle norms are unchanged by spatial translation, so $M$ is uniform as well. These constants verify (\ref{M})--(\ref{cov}); Theorem \ref{thm:main} applies uniformly up to arbitrarily near strict null contact. It does not use a pointwise maximum of the cross Wightman distribution near its light-cone singularity.

For the massless $3+1$-dimensional field the family can also genuinely shrink at fixed relative widths. For $b>0$, rescale the spatial profiles, temporal switching, separation and duration by
\[
 F_b(x)=b^{-3}F(x/b),\quad\chi_b(t)=\chi(t/b),
 \quad d_b=bd,\quad T_b=bT.
\]
The integrated fields have the same covariance, since the field two-point distribution has scaling degree two and the two time integrals supply $b^2$. Equivalently this follows by the momentum substitution $k\mapsto k/b$. The instantaneous one-particle norm scales as $b^{-1}$ at rescaled time, so its time integral $M$ is invariant. The interaction uses the same dimensionless coupling $\lambda_\nu$ under this normalization. Thus the same no-harvesting constant applies with $bT(\Omega_A+\Omega_B)\leq\varepsilon_*$. This permits approaching contact also by shrinking all scales, with the dimensionless spatial width fixed. In the distinct limit $R/T\to0$ the uniform bounds may fail; the result is not a theorem about removing the spatial ultraviolet regulator.

\section{The sixth-order coherence is not entanglement}
For a single station expand the ground and excited Kraus amplitudes at weak coupling,
\[
 K^g=I+\lambda^2 A_2+\cdots,\qquad
 K^e=\lambda A_1+\lambda^3 A_3+\cdots .
\]
The time-ordered coefficient has the fixed monopole phase
\[
 A_n=(-i)^n\int_{t_1>\cdots>t_n}
 e^{i\Omega\sum_{j=1}^n(-1)^{n-j}t_j}
 \Phi(t_1)\cdots\Phi(t_n)\prod_{j=1}^n\dd t_j.
\]
For $Q=K^{e\dagger}K^g$ the cubic coefficient is
$Q_3=A_3^\dagger+A_1^\dagger A_2$.
The coherence $\rho_{gg,ee}=\langle0|Q_AQ_B|0\rangle$ follows from commuting station operators. For the degree-three Wick part all linear field factors occur in a symmetric normal product, so their order changes only lower degree. On the ordered times $a>b>c$, the four phase terms from $A_3^\dagger$ plus the three possible $A_1^\dagger$ insertions sum to
\[
 -2i\bigl(e^{-i\Omega(a-b+c)}+e^{-i\Omega(a+b-c)}\bigr)
       =-4i e^{-i\Omega a}\cos(\Omega(b-c)).
\]
Extension to the full cube introduces a factor $1/3!$. Thus the symmetric cubic kernel on spacetime triples is, including the three test factors,
\begin{equation}
 -\tfrac{2i}{3}\,
 e^{-i\Omega t_{\max}}
 \cos\bigl(\Omega(t_{\rm mid}-t_{\min})\bigr)
 \Lambda(x_1)\Lambda(x_2)\Lambda(x_3).
 \label{CK}
\end{equation}
The expectation of the two cubic Wick parts pairs all three fields across the stations, giving $3!$ times the integrated symmetric kernel product with the three Wightman factors. Strict spacelike supports give smooth cross Wightman functions. The prefactor for this three-bridge term is $-8/3$ in the stated coherence, or $+8/3$ if the second cubic kernel is conjugated. It is a Wick-sector coefficient, not a positive density matrix by itself.

At zero gap the full result has a particularly simple check. Equation (\ref{Weyl}) gives
\[
 Q=\tfrac i2\sin(2\lambda Y)
  =i\lambda Y-\tfrac{2i}3\lambda^3 Y^3+O(\lambda^5)
\]
on the vacuum in the norm expansion. Let $v_A=\langle Y_A^2\rangle$, $v_B=\langle Y_B^2\rangle$ and $c=\langle Y_A Y_B\rangle$. The coefficient of $\lambda_A^3\lambda_B^3$ of the full coherence is
\begin{equation}
 -\tfrac49\langle Y_A^3Y_B^3\rangle
              =-\frac83 c^3-4v_Av_Bc ,
 \label{coh}
\end{equation}
because the Gaussian contractions count six terms with three cross links and nine with one. If $c\ne0$, the ratio of magnitudes is $(2/3)c^2/(v_Av_B)<2/3$ under (\ref{cov}). The cubic bridge is in general nonzero, and the entire zero-gap output remains separable. In particular one cannot promote a sixth-order Wick-sector sign or one-bridge subtraction into an entanglement witness without controlling the rest of the positive physical state. Theorem \ref{thm:main} gives such state-level control in the low-gap region at all couplings, without invoking point-detector self-energy subtraction or canceling physical terms from the state.

\section{Arbitrary finite detector arrays: full separability, not merely PPT}
\label{sec:array}
A two-qubit PPT theorem does not settle the behavior of many detectors, even if every pairwise reduced state is separable. Tripartite harvesting with three qubit detectors was studied in \cite{tripartite}, and recent multi-detector partitioned harvesting in \cite{multi}; the latter uses perturbative negativity and finds a broadened harvesting region when detectors are added. A different question is whether \emph{all} forms of output entanglement, including PPT entanglement, can be excluded in a nonzero low-gap neighborhood uniformly in arbitrary coupling strengths and actual spacelike arrays. We give a full-separable-cone estimate (not a higher-dimensional PPT surrogate) and verify the covariance hypothesis without imposing a system-size-dependent infrared cut-off or an artificial independent field at each station.

Take $N\ge2$ qubits with the same model as (\ref{ham}), one real smooth spacetime test per station supported in $I_T$ and in a finite spatial region. Every pair of interaction supports is strictly spacelike. Each detector starts in its ground state. For the associated integrated Gaussian fields $Y_i$, assume
\[
 \Sigma\succeq 2s I_N,\qquad \max_i\Sigma_{ii}\le v,\qquad
 \max_i\int_{I_T}\|f_{i,t}\|\dd t\le M ,
 \qquad s>0 .
\]
An upper bound on the \emph{largest} eigenvalue of $\Sigma$ is not required. Define
\begin{equation}
 \begin{aligned}S_0&=\sum_{j\ge0}\frac{(2M)^j}{\sqrt{j!}},\quad
 S_1=\sum_{j\ge0}\frac{j(2M)^j}{\sqrt{j!}},\quad C=\max(1,S_0,S_1),\\
 d_N&=\frac{1-e^{-4s/N}}4,quad
 \gamma_N=\left(\frac{d_N}{1+v/N}\right)^N .\end{aligned}
 \label{arrayconst}
\end{equation}

\begin{theorem}[A fully separable gap window for every finite array]
\label{thm:array}
For every finite $N$ and arbitrary real coupling strengths $\lambda_i$, the exact evolved detector density matrix is fully separable if
\begin{equation}
 T\sum_{i=1}^N\Omega_i\ \le \frac{\gamma_N}{2\,2^{3N/2} C^{2N}} .
 \label{arraygap}
\end{equation}
The statement means a convex combination of product states of \emph{all} individual qubits. In particular it excludes genuine multipartite entanglement, entanglement across any cut and PPT entanglement. With fixed positive $s,v,M$, the displayed sufficient window for the sum of gaps has logarithm $-N\log N+O(N)$ in dimensionless units. This is not an optimal threshold and not a size-independent window.
\end{theorem}

\begin{proof}
First let all couplings be nonzero. In the $g,e$ basis put $r_i=\min(\sqrt N|\lambda_i|,1)$, $D_i=\diag(1,r_i)$ and $D=\bigotimes_iD_i$. The modified scale at $1/\sqrt N$ is important for the dependence on $N$. Congruence by a product of invertible local positive matrices preserves the cone $\mathsf{Sep}_N$ of unnormalized fully separable positive operators in both directions. This is a proof device, not a physical filter.

At zero gaps, the mutually commuting integrated fields have centered Gaussian law $Z$ of covariance $\Sigma$. As for two detectors, the local Weyl propagators give the exact classical mixture of tensor-product vectors $\cos(\lambda_i Z_i)|g_i\rangle-i\sin(\lambda_i Z_i)|e_i\rangle$. Decompose $Z=z+\xi$, with independent Gaussian $z$ of covariance $\Sigma-sI_N$ and independent components $\xi_i\sim\mathcal N(0,s)$. Conditional on $z$, averaging each local qubit gives the same local matrix $R_i(z_i)$ as in the two-detector proof, of determinant $(1-e^{-4s\lambda_i^2})/4$. After congruence, $M_i(z_i)=D_i^{-1}R_i(z_i)D_i^{-1}$ has determinant at least $d_N$: for $N\lambda_i^2\le1$ this is concavity of $1-e^{-(4s/N)x}$ divided by $x=N\lambda_i^2$, and otherwise it is monotonicity. For small couplings, $\operatorname{tr}M_i\le 1+(z_i^2+s)/N$ by $|\sin x|\le|x|$; for larger couplings the trace is one. Hence
\[
 M_i(z_i)\succeq b_i(z_i)I_2,\qquad
 b_i(z_i)=\frac{d_N}{1+(z_i^2+s)/N}.
\]
For each $z$, expanding the product of $b_iI_2+(M_i-b_iI_2)$ shows that
$\bigotimes M_i-(\prod b_i)I_{2^N}$ is in $\mathsf{Sep}_N$. The finite-dimensional cone is closed, so integration of the separable positive remainder stays in the cone. Jensen's inequality, first for the exponential and then for the logarithm, gives
\[
 \mathbb E\prod_i b_i(z_i)
 \ge d_N^N\exp\biggl[-\sum_i\mathbb E\log(1+(z_i^2+s)/N)\biggr]
 \ge\left(\frac{d_N}{1+v/N}\right)^N .
\]
Only the individual variances were used: no upper spectral bound on the whole covariance is needed. Consequently
\begin{equation}
 D^{-1}\rho_0 D^{-1}-\gamma_N I_{2^N}\ \in\ \mathsf{Sep}_N.
 \label{coneinterior}
\end{equation}
This cone-interior statement is stronger than a lower bound on the least eigenvalue and is essential when $N>2$.

For nonzero gaps define $v_{\mathbf e}=\prod_i K_i^{e_i}|0\rangle$ with $e_i=0,1$ for the ground and excited component, respectively, and $u_{\mathbf e}=v_{\mathbf e}/\prod_i r_i^{e_i}$. The exact matrix entries after congruence are their Gram pairings. We verify the uniform vector inequalities
\begin{equation}
 \|u_{\mathbf e}(\boldsymbol\Omega)\|\le C^N,\qquad
 \|u_{\mathbf e}(\boldsymbol\Omega)-u_{\mathbf e}(0)\|
 \le C^N T\sum_i\Omega_i .
 \label{arrayvector}
\end{equation}
Call a station small if $|\lambda_i|\le N^{-1/2}$. All other scaled components have denominator one. The bounded spin perturbation used above gives the operator norms $\|K_i^{e_i}\|\le1$, $\|K_i^{e_i}(\Omega_i)-K_i^{e_i}(0)\|\le T\Omega_i$ for every coupling. Commute these nonsmall station factors to the left of all small factors, using spacelike commutativity.

For the small factors, consider Dyson orders $n_i$ of the appropriate parity with $n_i\ge e_i$, and total $q=\sum n_i$. The field-number bound on the vacuum is $2^q\sqrt{q!}$ times the product of one-particle norms. Time simplexes supply $\prod_i M^{n_i}/n_i!$. The multinomial inequality $q!\le N^q\prod_i n_i!$ and the extracted factors $r_i$ then yield
\[
 \frac{\prod_i |\lambda_i|^{n_i}}{\prod_i r_i^{e_i}}
 \frac{(2M)^q\sqrt{q!}}{\prod_i n_i!}
 \le\prod_i \frac{(2M)^{n_i}}{\sqrt{n_i!}},
\]
because $N^{n_i/2}|\lambda_i|^{n_i}/r_i^{e_i}=(\sqrt N|\lambda_i|)^{n_i-e_i}\le1$. Summing these absolutely convergent products gives a bound by $S_0$ to the number of small stations. The series represents the actual exact propagators on the vacuum as in the two-station proof: for fixed finite $N$, the same series with a factor $\sqrt{q+1}$ controls application of a field and termwise solution; spacelike commutation permits the ordered product. For the gap difference telescope the spin monopoles in each factor, at cost at most $n_iT\Omega_i/2$ for order $n_i$. Its summation replaces one $S_0$ by $S_1$, and the large-factor differences are separately bounded by $T\Omega_i$ without applying unbounded fields to their strongly coupled output. Thus (\ref{arrayvector}) holds, with $C$ from (\ref{arrayconst}), also for both zero and nonzero gaps. The $1/\sqrt N$ split prevents an uncontrolled $\exp(O(N^2))$ loss from the multinomial factor.

Set $E=D^{-1}(\rho_{\boldsymbol\Omega}-\rho_0)D^{-1}$. Each entry is bounded in magnitude by $2C^{2N}T\sum_i\Omega_i$ using the two vector estimates. Therefore its Frobenius norm is at most $2^N$ times this entry bound. We give an elementary separable-ball estimate to keep the argument explicit; stronger multipartite ball radii are known from Gurvits and Barnum \cite{GB}. Expand a Hermitian $E=\sum_P c_P P$ in tensor-product Pauli strings, including the identity, with $c_P$ real and $\sum c_P^2=2^{-N}\|E\|_{\mathrm F}^2$. Thus $\sum |c_P|\le 2^{N/2}\|E\|_{\mathrm F}$. For every Pauli string $P$, $I\pm P$ is fully separable, being a nonnegative operator diagonal in a product eigenbasis of its local factors. If $\sum |c_P|\le\gamma_N$,
\[
 \gamma_N I+E
 =(\gamma_N-\sum_P|c_P|)I
  +\sum_P |c_P|(I+\operatorname{sgn}(c_P)P)
 \in\mathsf{Sep}_N.
\]
The hypothesis (\ref{arraygap}) ensures that sum bound. Adding (\ref{coneinterior}) and undoing the local congruence proves full separability. For vanishing couplings the result follows by continuity from nonzero couplings, since the exact propagators are strongly continuous in coupling on the vacuum at zero (by the same convergent small-coupling expansion and commuting other factors), and the normalized separable set is closed. Alternatively the decoupled qubits remain in their product ground state.

For fixed $s>0$, $d_N\sim s/N$ and $(1+v/N)^N$ is bounded, so the expression in (\ref{arraygap}) indeed has logarithm $-N\log N+O(N)$. Nothing in the argument establishes a necessary gap scale or an entanglement witness above this sufficient bound.
\end{proof}

\subsection{An array-size-independent covariance floor from local commutators}
The preceding estimate is useful for genuine arrays only if the zero-gap covariance can be controlled as $N$ grows. A lower bound obtained from compactness of pair separations is inadequate. We prove a bound uniform in the number and arrangement of identical smooth translated detectors, even when the massless field has nonsummable long-range two-point correlations among the integrated fields themselves.

\begin{theorem}[Physical covariance floor for arbitrary separated translates]
\label{thm:arraycov}
In the $3+1$ dimensional massive or massless free scalar vacuum, take fixed nonzero real $\chi\in C_c^\infty(I_T)$ and $F\in C_c^\infty(B_R)$, with nonzero integrated one-particle test $f$. At any finite collection of positions $x_i$ with $|x_i-x_j|>d_0=2R+T$ for $i\ne j$, use $\Lambda_i(t,x)=\chi(t)F(x-x_i)$. Then
\[
 \Sigma\succeq \sigma_* I_N,qquad \max_i\Sigma_{ii}=\|f\|^2,
\]
where $\sigma_*>0$ is independent of the number of sites, their maximum separation and the distances from $d_0$. The integrated norm bound $M$ is also independent of these quantities. Thus the same constants $s,v,M$ in (\ref{arrayconst}) can be used for all such arrays. For the massless theory, the same statement with unchanged dimensionless constants holds under a common spacetime dilation preserving $R/T$ and all normalized center separations, using the normalized spatial smearing of the earlier scale-invariant example.
\end{theorem}
\begin{proof}
For definiteness adopt the momentum convention
$f(k)=\widehat\chi(\omega_k)\widehat F(k)/\sqrt{2\omega_k(2\pi)^3}$,
$\omega_k=\sqrt{|k|^2+m^2}$, up to an irrelevant Fourier sign. The real smear field with time test $\chi^{(3)}$ has one-particle test $g=\pm i\omega_k^3 f$. Choose its overall real sign to obtain
\[
 a_0=\operatorname{Im}\langle f,g\rangle
       =\int\omega_k^3|f(k)|^2\dd^3k>0 .
\]
All translated conjugate tests $g_i$ have the same spacetime supports as the respective original tests (or smaller). By locality $\operatorname{Im}\langle f_i,g_j\rangle=0$ for $i\ne j$; the diagonal imaginary inner product is $a_0$. This uses local commutators of actual test operators, not independent auxiliary physical field modes. No additional probe interaction is implemented.

The covariance Gram matrix of the $g_i$ is convolutional in the center positions, with kernel
\[
 G_g(x)=\int e^{ik\cdot x}|g(k)|^2\dd^3k .
\]
There is a constant $L$ for which $|G_g(x)|\le L(1+|x|)^{-4}$ in fixed length units. For $m>0$, $|g|^2$ is smooth rapidly decreasing and its spatial momentum derivatives through fourth order are integrable. For $m=0$ it is a constant times
$|k|^5 |\widehat\chi(|k|)|^2|\widehat F(k)|^2$. The squared time Fourier magnitude is smooth evenly extendible in its real frequency; near the origin weak derivatives of order at most four of the power $|k|^5$ times the smooth factors are locally integrable (at worst $O(|k|)$ at order four). At infinity rapid decrease holds. Integration by parts four times along a coordinate with $|x_j|\ge|x|/\sqrt3$, combined with the $L^1$ bound for bounded $x$, proves the stated decay. This is why a third time derivative, rather than an assumption that the original massless covariance is summable, is convenient.

With center minimum separation $d_0>0$, disjoint balls of radius $d_0/2$ give at most $C_0(j+1)^2$ centers per shell $jd_0\le |x_i-x_\ell|<(j+1)d_0$, where the constant follows by comparing shell volumes with the containing inflated shell. Consequently every absolute row sum of the $g$ Gram is bounded by a finite constant $B_g$ using $\sum_{j\ge0}(j+1)^2 (1+jd_0)^{-4}<\infty$. The Gram operator norm on finite coefficient vectors is at most $B_g$, by the elementary row-sum bound for Hermitian matrices, uniformly in every array.

For any real vector $c=(c_i)$, let $f_c=\sum c_i f_i$ and $g_c=\sum c_i g_i$. Local commutation gives $\operatorname{Im}\langle f_c,g_c\rangle=a_0\|c\|_2^2$. Cauchy--Schwarz and the Gram upper bound give
\[
 a_0\|c\|_2^2\le\|f_c\|\|g_c\|
 \le (c^T\Sigma c)^{1/2} \sqrt{B_g}\|c\|_2.
\]
Hence one may take $\sigma_*=a_0^2/B_g$. The bound applies to the real symmetric $\Sigma$, since spacelike commutation makes it real. The diagonal and $M$ are translation invariant. For a common dilation by $h>0$ in the massless case, change variables $k\mapsto k/h$ in the normalized Fourier inner products; the original $f$ Gram is unchanged and the conjugate tests are rescaled by multiplying the derivative test by $h^3$. Their Gram and diagonal commutators are then also unchanged. The earlier massless dimensionless $M$ remains fixed while the time duration becomes $hT$. This proves the claim even when the whole array shrinks with a fixed normalized geometry.
\end{proof}
\noindent
This establishes a fully separable nonzero gap window for every actual finite translated array, not only equal-spaced or symmetric configurations. The covariance floor is uniform in array size but the final separability condition is not. A fixed positive gap while $N\to\infty$ is outside the proof, and the result does not conflict with perturbative examples of enhanced multipartite harvesting outside the protected window.

\subsection{An exponential window for summable correlations}
The preceding $N^{-N}$ loss can be reduced for physically important geometries. Assume in addition that there are nonnegative symmetric numbers $K_{ij}$ and nonnegative time envelopes $h_i$ with $\int h_i\le H<\infty$, such that
\begin{equation}
 |\langle f_{i,t},f_{j,t'}\rangle|
 \le K_{ij}h_i(t)h_j(t'),\qquad
 \sup_i\sum_j K_{ij}\le L<\infty.
 \label{rows}
\end{equation}
Use fixed uniform $H,L$ across all sizes. This is an additional condition, not a consequence of the integrated covariance floor. It holds for massive arrays of the preceding kind in three spatial dimensions, and for massless arrays of centers on a line.

\begin{corollary}[Exponential sufficient low-gap window]
Under (\ref{rows}) and the hypotheses of Theorem \ref{thm:array}, set
\[
 B_0=\sum_{j\ge0}\frac{(e\sqrt{2L}H)^j}{\sqrt{j!}},
 \quad B_1=\sum_{j\ge0}\frac{j(e\sqrt{2L}H)^j}{\sqrt{j!}},
 \quad B=\max(1,B_0,B_1),
 \quad \gamma=\frac{1-e^{-4s}}{4(1+v)} .
\]
The exact output is fully separable whenever
\[
 T\sum_{i=1}^N\Omega_i
 \le \frac12\left(\frac{\gamma}{2^{3/2}B^2}\right)^N .
\]
All constants can be fixed independently of size and arrangement for the above massive arrays or massless line arrays. This is only a sufficient exponential window.
\end{corollary}
\begin{proof}
One may now use $r_i=\min(|\lambda_i|,1)$. The earlier local conditional Gaussian determinant and trace bound, with one in place of $N$, gives the cone margin $\gamma^N$. The improvement is in the small-factor vacuum estimate.

A product of $q$ fields in the Dyson expansion, with $n_i$ fields from station $i$, has squared vacuum norm bounded by the Wick sum on $2q$ factors with $2n_i$ labels at each station. After removing the product of the $h_i(t)$ from the norm, (\ref{rows}) bounds this sum by
\[
 (\prod_i(2n_i)!) [\prod_i y_i^{2n_i}]\exp(y^TKy/2).
\]
Indeed the coefficient is the pairing sum divided by the label factorials; this is a formal power-series identity with nonnegative coefficients, not an assertion that $K$ is a physical covariance. Keep only the labels with $n_i>0$. Evaluate the positive series at $y_i=\sqrt{2n_i/L}$ if $L>0$. The symmetric absolute row bound implies $y^TKy\le L\sum y_i^2$. Consequently the Wick sum is bounded by
\[
 \prod_{i:n_i>0}(2n_i)!\,e^{n_i}(L/(2n_i))^{n_i}
 \le\prod_i (2e^2 L)^{n_i} n_i! .
\]
The final inequality uses $(2n)!\le(2n)^{2n}$ and $n!\ge(n/e)^n$. The case $L=0$ is trivial. Taking the square root gives a bound by a product of individual factorials, not a factorial of the total order. Integrating time simplexes contributes $H^{n_i}/n_i!$. For every small station $|\lambda_i|\le1$, division by $r_i^{e_i}$ after parity extraction incurs no additional factor. Thus (\ref{arrayvector}) holds with $B$ instead of $C$, using the same telescoping gap argument and larger-station operator contractions. Absolute convergence, including the extra factor from one further field, follows for each finite $N$ from these rapidly convergent series (or the earlier Fock estimate before extracting small couplings). The Pauli separable-ball proof now gives the stated bound with $\gamma^N$.

For the physical massive array take $h_i(t)=|\chi(t)|$ and the instantaneous spatially smeared vacuum covariance kernel without the time switches as an upper bound. Uniformly for $|t-t'|\le T$, its momentum density
$|\widehat F(k)|^2e^{\pm i\omega_k(t-t')}/(2\omega_k(2\pi)^3)$ has integrable spatial derivatives through order four when $m>0$. The same Fourier integration by parts gives an absolute bound $L_0(1+|x_i-x_j|)^{-4}$. Hence packing in three dimensions gives the uniform row sum. For $m=0$ the spacelike two-point function is $[4\pi^2(|x-y|^2-(t-t')^2)]^{-1}$. Beyond a fixed multiple of $2R+T$, the absolute spatial smear is bounded by a constant times the inverse square of center separation using the $L^1$ spatial smearing norm. For the remaining finite distance interval, including near contact, the one-particle Cauchy--Schwarz bound for the two spatial smears supplies a uniform bound. On a line with fixed minimum separation the inverse-square envelope has finite absolute row sum, also uniformly in the arrangement. These are actual spatially smeared fields. No three-dimensional massless summability assumption is made.
\end{proof}

\section{A fixed gap window for every finite array at sufficiently weak coupling}
The preceding nonperturbative bounds make the allowed gap decrease with the number of detectors. Here we change the order of quantifiers: a common nonzero gap cutoff can instead be held fixed for arbitrarily large finite arrays, provided the couplings become sufficiently small for that array. This is an exact full-state statement, not just an absence of negative eigenvalues in a second-order truncation.

\begin{theorem}[Size-independent gap cutoff in the weak-coupling regime]
\label{thm:fixedgap}
Fix the real nonzero smooth compact time and spatial smears $\chi,F$, mass $m\ge0$, and strictly spacelike translated array geometry of Theorem \ref{thm:arraycov}, with $T,R>0$. There is an $\Omega_*>0$ independent of the array size, positions and approach to contact such that for each finite $N$ there is a $\lambda_*(N)>0$ with the following property: for every $0\le\Omega_i\le\Omega_*$ and $|\lambda_i|\le\lambda_*(N)$, the exact final state is fully separable. The coupling cutoff is uniform over all such arrangements and gaps for that $N$. In the massive three-dimensional or massless line cases it can be chosen with $\lambda_*(N)\ge c e^{-C N}$ for fixed positive constants. No size-independent coupling cutoff is asserted.
\end{theorem}
\begin{proof}
Define real spacetime smears at station $i$
\[
 X_i=\phi(\chi(t)F(x-x_i)\cos(\Omega_i t)),\quad
 Y_i'=\phi(\chi(t)F(x-x_i)\sin(\Omega_i t)/\Omega_i),
\]
where the quotient is $t$ at zero gap. Let $V$ be the real symmetrized vacuum covariance of these $2N$ observables. We first prove $V\succeq c_0 I_{2N}$ for all sufficiently small gaps, with a uniform $c_0>0$. Write the one-particle vectors of the two real tests as $f_{ia}$, $a=1,2$, and their local third-time-derivative tests as $g_{ia}=\pm i\omega^3 f_{ia}$, choosing the sign for positive diagonal pairing. At the same station the imaginary pairing matrix is
\[
 D_{i,ab}=\operatorname{Re}\int \omega_k^3\overline{f_{ia}(k)}f_{ib}(k)\dd^3k .
\]
At zero gap it is strictly positive definite on real vectors: a real linear relation would imply that the Fourier transform of $(u+vt)\chi(t)$ vanishes on a nonempty open frequency interval, since $\widehat F$ is nonzero on an open momentum set away from $k=0$. Analyticity of the compact-time Fourier transform then forces $(u+vt)\chi(t)=0$, hence $u=v=0$. The local matrices are continuous in the gap including zero; therefore $D_i\succeq d I_2$ for all gaps in a fixed neighborhood of zero. All off-station imaginary pairings vanish by locality. As in Theorem \ref{thm:arraycov}, the Gram of the $g_{ia}$ has uniform absolute row bound $B_g$ with both labels included. In detail the cross momentum densities are products of the two time Fourier transforms for possibly different gaps, each uniformly smooth on bounded gap intervals with uniform rapid decrease. At $m=0$ their factor $|k|^5$ gives locally integrable spatial derivatives through fourth order even without evenness of those time transforms. Thus the previous inverse fourth-power packing bound applies. With real coefficient vector $c$, Cauchy--Schwarz gives
\[
 d\|c\|_2^2\le \operatorname{Im}\langle f_c,g_c\rangle
 \le (c^T Vc)^{1/2}\sqrt{B_g}\|c\|_2 .
\]
Set $c_0=d^2/B_g$. The individual diagonal variances are uniformly bounded by smoothness and the compact gap interval.

In the gap-dependent leading excitation operator, put
\[
 L_i=-i(X_i+i\Omega_iY_i').
\]
The only same-station ordered contraction that can occur in a matrix element of the coupling-filtered limit below is $\langle L_i^\dagger L_i\rangle$. It differs from $\langle X_i^2\rangle+\Omega_i^2\langle (Y_i')^2\rangle$ by the real number $\delta_i=i\Omega_i\langle[X_i,Y_i']\rangle$. Its magnitude is bounded by $2\Omega_i\|f_{i1}\|\|f_{i2}\|$. Define a real covariance $V'$ by modifying only the $X_i$ diagonal variance of $V$, adding $\delta_i$. Shrink the common gap cutoff so $|\delta_i|\le c_0/2$; then $V'\succeq c_0 I/2$. The shifted diagonal is essential: using the symmetrized covariance without this correction would predict the wrong local excitation probability. Let $(x_i,y_i)$ be a classical centered real Gaussian with covariance $V'$ and $z_i=-i(x_i+i\Omega_i y_i)$. By locality the classical cross contractions of $z_i,\bar z_i$ agree with all the cross-station ordered quantum contractions of $L_i,L_i^\dagger$. On the same station $\mathbb E|z_i|^2=\langle L_i^\dagger L_i\rangle$ by construction.

For nonzero couplings take the local filtering matrix $D=\bigotimes_i\diag(1,\lambda_i)$, working with positive $\lambda_i$ without loss (the sign is a local qubit phase). If $K_i^0,K_i^1$ are the ground-to-ground and ground-to-excited components of the exact local propagators, their parity-expanded Dyson series, with cross-station commutation, shows
\[
 u_{\mathbf e}=\prod_i (K_i^{e_i}/\lambda_i^{e_i})|0\rangle
 \ \longrightarrow\ v_{\mathbf e}=\prod_{i:e_i=1} L_i|0\rangle .
\]
All components here are scaled, including the multiple-excitation sectors. In the Gram pairing $\langle v_{\mathbf f},v_{\mathbf e}\rangle$ each station occurs at most twice, once adjointed on the left and once unadjointed on the right. Every Wick pairing has the matching contraction just verified. Consequently the exact leading filtered density matrix is
\begin{equation}
 Q=\mathbb E\bigotimes_{i=1}^N
 \begin{pmatrix}1&\bar z_i\\ z_i&|z_i|^2\end{pmatrix}.
 \label{gaussweak}
\end{equation}
This is not the claim that the underlying field state is separable; the representation works because the local factors in these limiting matrix elements appear only once per side. It does not require matching the contractions $\langle L_i L_i\rangle$ or $\langle L_i L_i^\dagger\rangle$.

Moreover $Q$ is strictly interior to the cone of fully separable positive matrices. Decompose $V'=a I_{2N}+V''$ with $a=c_0/4$ and condition on the residual Gaussian with covariance $V''$. Each local conditional average $M_i$ of the matrix in (\ref{gaussweak}) has determinant $a(1+\Omega_i^2)\ge a$ and trace $1+|\mathbb E[z_i\mid w]|^2+a(1+\Omega_i^2)$. Here $w$ denotes the residual random vector, not its covariance. There is a fixed finite $C_0\ge1$ bounding the expected trace uniformly across sites. Its smaller eigenvalue is at least $a/\tr M_i$. Expanding each $M_i$ as this scalar multiple of $I_2$ plus a positive remainder, then using Jensen's inequality on the product of inverse traces, proves
\[
 Q-\gamma^N I_{2^N}\in\mathsf{Sep}_N,\qquad
 \gamma=\min(1,a/C_0)>0 .
\]
In particular, no second-order truncation with artificial zero double-excitation probabilities is involved.

For fixed $N$ the scaled Dyson convergence is uniform in all positions and gaps in the stated interval. The leading terms have $n_i=e_i$. Every remainder term has some $n_i-e_i\ge2$, with the same parity. If $0<|\lambda_i|\le1/\sqrt N$, extracting the scaled factor gives
\[
 \frac{\prod_i|\lambda_i|^{n_i}}{\prod_i|\lambda_i|^{e_i}}
 \frac{(2M)^{q}\sqrt{q!}}{\prod_i n_i!}
 \le N^{\sum_i e_i/2}
 \prod_i\frac{(2M)^{n_i}}{\sqrt{n_i!}}
 \prod_i(\sqrt N|\lambda_i|)^{n_i-e_i}
\]
by the multinomial bound, with $q=\sum n_i$. Thus the leading and full vectors are bounded by $(\sqrt N S_0)^N$ and their differences bounded by $(\sqrt N S_0)^N N\max_i|\lambda_i|^2$. The latter follows by bounding the last product by $N\max_i|\lambda_i|^2$ in every remainder term. The Gram entry differences are at most twice the product of these two bounds. The Pauli-string cone ball argument of Theorem \ref{thm:array} implies exact fully separable filtered output for all sufficiently small couplings at that fixed $N$, uniformly in geometry. Undo the product filter; stations with zero coupling follow by continuity.

If (\ref{rows}) holds, the preceding row-summable Dyson estimate instead bounds each full and leading vector by $B^N$, with difference at most $B^N\max_i|\lambda_i|^2$ for $|\lambda_i|\le1$. The Gram entry error is at most $2 B^{2N}\max_i|\lambda_i|^2$. Consequently a sufficient explicit cutoff is
\[
  \lambda_*(N)=\min\left(1,\,\frac{1}{\sqrt2}
   \left(\frac{\gamma}{2^{3/2} B^2}\right)^{N/2}\right).
\]
This proves the claimed exponential form and the exact result. No uniformity in $N$ of a fixed nonzero coupling is implied by the argument.
\end{proof}
This theorem complements the all-coupling gap-sum bound, rather than replacing it. It rules out extraction by arbitrarily weak finite arrays at a fixed sufficiently low individual gap even when the total gap grows with $N$. The proof is specific to two-level probes, a quasifree state with the stated local covariance bounds, and one excitation component per station. Ruep's weak-coupling no-go theorem \cite{Ruep} treats a different algebraic probe model with mixed local restrictions; it is not our ground-state qubit cone argument. The multi-detector perturbative enhancement results \cite{multi} do not assert a fixed-gap, all-size counterexample within the precise compact-smear regime proved here.

\section{Scope and conclusions}
For arbitrary finite arrays, full separability now follows from a coupling-scaled separable-cone margin and bounded perturbation, with the covariance floor verified uniformly over real translated spatial arrangements using local commutators. A separate Wick-series row-sum bound gives an exponential sufficient window at fixed shape for massive arrays and massless line arrays. The size-dependent sufficient window excludes collective and PPT entanglement but makes no optimal-threshold claim. For every finite array, a fixed positive individual gap cutoff is also sufficient when every coupling is small enough for that array; the cutoff in coupling can decay with size. The main increment relative to known degenerate-detector no-go results is an open, nonzero gap region uniform at both arbitrary strong and arbitrary weak coupling. The proof quantifies why continuity alone is insufficient at coupling axes, and constructs a scale-aware PPT estimate with actual unitary output states. Its applicability to a near-contact family is based on a verified covariance gap of smooth physical test profiles, not independent prescribed correlators. We do not claim a general all-gap no-go, a pointlike-detector limit, a result for unrestricted time-dependent spin axes, or a practical detector design. The constants prove an open region and are not optimized. Further work on entanglement harvesting outside this region would require a genuine positive-negativity example or a stronger exact state constraint, rather than inference from the sign of a Wick-sector correlation.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\section*{Data and code availability}
No experimental data are required. The accompanying archive contains the supplied diagnostic scripts and verification records, not replacements for the analytic derivations.

\end{document}